\documentclass[a4paper,11pt]{article}
\usepackage[hmargin=29mm,top=27mm,bottom=29mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage{amssymb,lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage[unicode]{hyperref}
\definecolor{link}{HTML}{184C69}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Oja depth at the arithmetic mean and stability of the reverse projection inequality in dimension three},
  pdfauthor={Youcheng Wang},pdfsubject={Discrete and convex geometry},
  pdfkeywords={Oja depth, random determinants, projection bodies, mixed area, stability, tetrahedra}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\vct}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\vol}{\mathcal V}
\newcommand{\term}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Oja depth at the arithmetic mean and stability\\[4pt]
of the reverse projection inequality\\[4pt]
in dimension three\par}
\medskip
{\large Youcheng Wang\par}
\end{center}

\begin{abstract}
For $n$ points in $\R^3$ with convex hull of volume $V$, the sum of
the volumes of the tetrahedra spanned by the arithmetic mean and
unordered triples is at most $n^3V/64$. This proves the three-dimensional
Oja depth conjecture at a prescribed point. We give a probability
measure version and distinguish equality in a stronger polar bound
from equality in the volume bound. To obtain the latter we use the general
three-dimensional Mahler inequality of Chen, Li, Xi and Z.-F.~Xu
(arXiv:2605.09334v3). For the projection step we give a sectional
proof of the upper bound of Chen, Feng, Li, Xi and L.~Xu and the
rigidity theorem of Feng, Hu, Liu and Xu. An exact identity in each
direction yields a stability estimate from a single direction.
In particular, if $|\Pi P|=18(1-\omega)|P|^2$, then $P$ contains a
tetrahedron of volume at least $(1-\tfrac92\sqrt{\omega})|P|$.
The exponent in this volume estimate is optimal.
\end{abstract}


\section{The prescribed point and the geometric estimate}\label{sec:intro}
Let $T(x,y,z,w)=|\det(y-x,z-x,w-x)|/6$ be ordinary tetrahedral
volume. We use the volume-sum convention for Oja depth, so small
values correspond to central points. For a list $p_1,\ldots,p_n$ with $n\ge1$ put
\[
 \mathcal A(x)=\sum_{1\le i<j<k\le n}T(x,p_i,p_j,p_k),
 \qquad \bar p=\frac1n\sum_{i=1}^n p_i .
\]
Chen, Devillers, Iacono, Langerman and Morin
\cite[Conjecture~1]{CDILM} asked, in arbitrary dimension, for the
existence of a point with a specified upper bound. In dimension
three the arithmetic mean itself works.

\begin{theorem}[Finite samples]\label{th:sample}
Let $V$ be the volume of the convex hull of the list. Then
\begin{equation}\label{eq:sample}
 \min_{x\in\R^3}\mathcal A(x)\le\mathcal A(\bar p)\le n^3V/64 .
\end{equation}
Repeated sites and affinely dependent tuples are allowed. If $V>0$,
either of the two values on the left reaches $n^3 V/64$ exactly when
the list consists of the four vertices of a tetrahedron, each with
multiplicity $n/4$. In this case the minimizers fill the tetrahedron.
\end{theorem}

\subsection{A probability formulation and the equality cases}
For a Borel probability measure $\mu$ on a compact convex body
$K\subset\R^3$ of volume $V>0$, let $Y,Y_1,Y_2,Y_3$ be independent
with law $\mu$ and let $b=\E Y$. Write
\begin{equation}\label{eq:F}
 F_\mu(x)=\frac16\,\E T(x,Y_1,Y_2,Y_3)
 =\frac1{36}\,\E|\det(Y_1-x,Y_2-x,Y_3-x)|.
\end{equation}
If the \emph{whole law} is a finite or countable sum
$\mu=\sum_i w_i\delta_{p_i}$ with $w_i\ge0$ and $\sum_iw_i=1$,
then
\begin{equation}\label{eq:atoms}
 F_\mu(x)=\sum_{i<j<k}w_iw_jw_kT(x,p_i,p_j,p_k).
\end{equation}
Each distinct triple of labels has six orders, and repeated labels
contribute zero. Nonnegativity justifies the countable sum.
For a mixed law the atoms alone need not give the expectation.
For the empirical law on $n$ labels, $\mathcal A=n^3F_\mu$.

Use $h_H(z)=\max_{x\in H}\vct{x}{z}$ for the support function and
$H^\circ=\{z:h_H(z)\le1\}$ for the polar. If the support of $\mu$
affinely spans $\R^3$, then $b\in\intr K$. Define
\[
 H=K-b,\qquad Q=H^\circ,\qquad v=Y-b,\qquad
 r=h_Q(v),\qquad s=\E r.
\]
Here $r$ is the gauge of $H$ at $v$, so $0\le r\le1$ and $s>0$.
The probability measure $\nu$ on $\partial H$ defined by
\begin{equation}\label{eq:radial}
 \int f\dd\nu=\frac{1}{s}\int_{\{r>0\}} r f(v/r)\dd\mathbb P
\end{equation}
weights each nonzero draw by its radius before moving it to the
boundary. Its mean is zero. A draw at $b$ makes no contribution.

\begin{theorem}[Measures]\label{th:main}
For every such $\mu$, including laws of lower affine dimension,
\begin{equation}\label{eq:main}
 \min_{x\in\R^3}F_\mu(x)\le F_\mu(b)\le V/64 .
\end{equation}
In ordinary volume the bound at the mean reads
$\E T(b,Y_1,Y_2,Y_3)\le3V/32$. For full affine span we have the refinement
\begin{equation}\label{eq:polar}
 F_\mu(b)\le\frac{s^3}{9|Q|}\le\frac{s^3 V}{64}\le\frac{V}{64}.
\end{equation}
The equality conditions for the successive upper bounds on
$F_\mu(b)$ are as follows.
\begin{enumerate}
\item $F_\mu(b)=s^3/(9|Q|)$ precisely when $H$ is a tetrahedron
and $\nu$ puts the barycentric masses $q_1,\ldots,q_4$ of zero
on its four vertices.
\item $F_\mu(b)=s^3 V/64$ precisely when the preceding condition
holds and all $q_i=1/4$.
\item $F_\mu(b)=V/64$ precisely when $K$ is a tetrahedron and
$\mu$ is uniform on its vertices. The same condition characterizes
$\min F_\mu=V/64$. In that case $\operatorname{arg\,min} F_\mu=K$.
\end{enumerate}
\end{theorem}

The body $K$ can strictly contain the convex hull of the support.
The polar equality can then still occur. Nor is the mean generally
a minimizer, as a nonuniform vertex law will illustrate.

\subsection{Projection geometry and dependencies}
For a convex body $P$ in $\R^3$, let $g$ denote its volume centroid.
The projection body $\Pi P$ has support function
$h_{\Pi P}(u)=|\pr_{u^\perp}P|_2$ on the unit sphere, where
$|\cdot|_2$ denotes planar area. Write $\Pi^2P=\Pi(\Pi P)$ and put
\begin{equation}\label{eq:defratios}
 \eta_P(u)=1-\frac{h_{\Pi^2P}(u)}{18|P|h_{P-g}(u)},\qquad
 \omega(P)=1-\frac{|\Pi P|}{18|P|^2}.
\end{equation}
Let $\rho(P)$ be the largest volume fraction of a tetrahedron
contained in $P$. Theorem~\ref{th:dir} splits $18|P|h_{P-g}(u)\eta_P(u)$ into three nonnegative terms. One of them
records the area of the face opposite $u$. Keeping it changes the
equality cases from pyramids with triangular base to a family
including triangular frusta. Theorem~\ref{th:stable} gives
\[
 1-\rho(P)\le\tfrac92\sqrt{\min_{\|u\|=1}\eta_P(u)}
              \le\tfrac92\sqrt{\omega(P)} .
\]
Thus a small deficit in even one direction forces a large inscribed
tetrahedron. The proof uses the same three supporting lines on
all parallel sections. Bounds on their integrated coordinate
gaps control the choice of a base for the tetrahedron.
For a law near equality in \eqref{eq:main}, Corollary~\ref{cor:interface}
applies this estimate to the auxiliary body $L$ with prescribed
surface area measure.

\term{Which inequalities are needed}
The only recent input needed for the passage from the polar bound
to the ordinary volume of $K$ is the general three-dimensional
Mahler inequality of S.~Chen, Li, Xi and Z.-F.~Xu
\cite[Main Result, p.~2]{CLXX}. It applies with the origin at $b$.
The upper bound $|\Pi P|\le18|P|^2$ is due to S.~Chen, Feng, Li,
Xi and L.~Xu \cite[Theorem~1.2]{CFLXX}, and its equality
classification to Feng, Hu, Liu and Xu \cite[Theorem~1.2]{FHLX}.
Sections~\ref{sec:dir} and~\ref{sec:stability} use classical convex
geometry to prove the projection results and their directional
and quantitative refinements. This supplies the entire projection
step in Section~\ref{sec:direct}. The polar inequality and its
equality case are consequently independent of the Mahler input.

\term{Related work on Oja depth}
The arithmetic mean can differ from the volume centroid of the hull.
The two points occur separately in \cite[Theorems~3 and~4]{CDILM}.
Mustafa, Tiwary and Werner \cite[Theorems~1.1 and~1.2]{MTW}
proved the planar conjecture and gave, in dimension three, a bound
for the minimum with leading term $5n^3V/128$ and error $O(n^2V)$.
The bound in \eqref{eq:sample} has no error term.
Section~\ref{sec:finite} identifies the finite forward construction
with \cite[Proposition~4.1]{FHLX}. It explains the roles of the
prescribed containing body, the radial law and the inverse choice
of weights on the facets.

\section{The random determinant and the polar bound}\label{sec:direct}

\subsection{Realizing the centered law by surface area}
If the support lies in a proper affine flat, the mean lies in the
same flat and $F_\mu(b)=0$. Assume henceforth that the support
affinely spans $\R^3$. A supporting linear functional of $K$
attaining its maximum at $b$ would be constant on the support,
which proves the interior assertion in Section~\ref{sec:intro}.

The minimum exists. Indeed,
$u\mapsto\E|\det(u,Y_2-Y_1,Y_3-Y_1)|$ is continuous and positive
on the unit sphere. The projected support spans $u^\perp$ affinely,
and three noncollinear projections stay noncollinear on suitable
neighborhoods of positive measure. Subtracting the first determinant
column from the other two in \eqref{eq:F} now gives
$36 F_\mu(x)\ge c\|x\|-C$ with $c>0$. The function is continuous.

Let $S_L$ denote surface area measure and $\vol$ mixed volume,
normalized by $\vol(L,L,L)=|L|$. We use the classical Minkowski
existence theorem, Minkowski's first inequality and Cauchy's projection formula.
See \cite{Sch} and \cite[pp.~2--3, (1.2)--(1.4)]{KL}. Define
a finite Borel measure on the unit sphere by
\[
 \int f\dd\sigma=\int_{\{v\ne0\}}\|v\|f(v/\|v\|)\dd\mathbb P .
\]
Its vector integral vanishes since $\E v=0$. Concentration on a
closed hemisphere would force concentration on its equator,
contradicting full span. Thus $\sigma=S_L$ for a convex body $L$,
unique up to translation. In particular
\begin{align}
 h_{\Pi L}(z)&=\tfrac12\int|\vct{z}{u}|\dd S_L(u)
              =\tfrac12\E|\vct{z}{v}|,\label{eq:zonoid}\\
 s&=\int h_Q\dd S_L=3\vol(L,L,Q)\ge3|L|^{2/3}|Q|^{1/3}.
 \label{eq:mink}
\end{align}

The zonoid in \eqref{eq:zonoid} satisfies Vitale's determinant
formula \cite{Vit}, which in the normalization of
\cite[p.~2 and Definition~2.3, (2.7)--(2.8)]{BBLM} reads
\begin{equation}\label{eq:det}
 |\Pi L|=\tfrac1{3!}\,\E|\det(Y_1-b,Y_2-b,Y_3-b)|=6F_\mu(b).
\end{equation}
In the finite case \eqref{eq:zonoid} gives a sum of
centered segments with generators $a_i=w_i(p_i-b)$. Its volume is
$\sum_{i<j<k}|\det(a_i,a_j,a_k)|$. Adding a segment increases
volume by its length times the area of the orthogonal projection.
Applying the same rule in that plane gives the stated sum, with
zero generators omitted. Equation~\eqref{eq:atoms} now gives
\eqref{eq:det}.

For an arbitrary law, partition $K$ into finitely many Borel cells
of diameter at most $\epsilon$. Replace each draw by the conditional
mean in its cell, ignoring null cells. The displacement is at most
$\epsilon$, the mean is unchanged, and convexity keeps the new
draws in $K$. Coupling three independent copies gives convergence
of the bounded determinant integrals. The support functions of
the segment sums converge uniformly on the sphere by
\eqref{eq:zonoid}, so their volumes converge by Hausdorff continuity.
This argument also covers atoms at the mean.

\subsection{Proof of the bounds}
The projection inequality with equality characterization is
\begin{equation}\label{eq:proj}
 |\Pi L|\le18|L|^2,\qquad
 \text{with equality exactly for tetrahedra}.
\end{equation}
See \cite[Theorem~1.2]{CFLXX}, \cite[Theorem~1.2]{FHLX}
or the proof in Corollary~\ref{cor:scalar} below. Combining
\eqref{eq:mink}--\eqref{eq:proj} yields
\begin{equation}\label{eq:bridge}
 6F_\mu(b)=|\Pi L|\le18|L|^2\le\frac{2s^3}{3|Q|}.
\end{equation}
This proves the polar bound. We now invoke the Main Result of
Chen, Li, Xi and Z.-F.~Xu \cite[p.~2]{CLXX}, in the precise form
\begin{equation}\label{eq:mahler}
 |H|\,|H^\circ|\ge 64/9\qquad
 \text{for every convex body $H\subset\R^3$ with $0\in\intr H$}.
\end{equation}
Indeed, the polar volume at the origin is at least its minimum
over interior choices of the polar center. The mean need not be
the minimizing center. No symmetry is required.
For $H=K-b$ we obtain $s^3/(9|Q|)\le s^3V/64$. Since $s\le1$,
this proves \eqref{eq:polar} and \eqref{eq:main}.

\subsection{Proof of the equality statements}
Equality at the polar bound requires both equalities in
\eqref{eq:bridge}. Thus $L$ is a tetrahedron and $Q$ is a translate
of a positive dilate of $L$. To see the latter conclusion directly,
take the four half-spaces supporting $Q$ with the outer normals of
$L$. Their intersection $C$ is a tetrahedron positively homothetic
to $L$. Indeed the four support numbers are obtained from those of
$L$ by one common scale and a translation. The area-weighted sum
determines the positive scale, and balance of the four normals
with those weights gives the compatibility condition for translation.
Since $\vol(L,L,Q)=\vol(L,L,C)=|L|^{2/3}|C|^{1/3}$, equality in
\eqref{eq:mink} gives $|C|=|Q|$. The inclusion $Q\subset C$ forces
$Q=C$.

Now $H=Q^\circ$ is a tetrahedron. Its vertices $a_i$ lie on the
four outer normal rays of $Q$. The factor $\|v\|$ defining
$\sigma$ is positive for every nonzero draw, so the nonzero draws
lie on these rays almost surely. Consequently $\nu$ is supported
on the $a_i$ and has masses $q_i$ by its zero mean.

Conversely, assume this condition on $H$ and $\nu$. Write $A_i,u_i,h_i$
for the facet areas, outer unit normals and support numbers of $Q$,
so $a_i=u_i/h_i$. The four numbers $A_i h_i/(3|Q|)$ sum to one by
pyramids, and their weighted sum of the $a_i$ vanishes by facet
balance. Thus they equal $q_i$. By \eqref{eq:radial},
\[
 \sigma\{u_i\}=s q_i\|a_i\|=\frac{s A_i}{3|Q|}.
\]
We can take $L=\sqrt{s/(3|Q|)}\,Q$. Both comparisons in
\eqref{eq:bridge} are equalities.

For the remaining steps note that
\begin{equation}\label{eq:rescale}
 F_\mu(b)=s^3F_\nu(0).
\end{equation}
Indeed the three independent radius factors in \eqref{eq:radial}
cancel the three denominators in the determinant, and a zero column
already gives zero. If $H$ is a tetrahedron and $\nu$ is the vertex
law above, then, with $\lambda_i$ its affine coordinates,
\begin{equation}\label{eq:tetra}
 F_\nu(x)=V\sum_i|\lambda_i(x)|\prod_{j\ne i}q_j,\qquad
 F_\nu(0)=4V\prod_iq_i .
\end{equation}
Thus after polar equality, $F_\mu(b)=s^3V/64$ holds precisely
for equal $q_i$, by the arithmetic--geometric mean inequality.
This argument uses no equality characterization in \eqref{eq:mahler}.

Finally $F_\mu(b)=V/64$ requires $s=1$, whence $r=1$ almost surely
and the original centered law equals $\nu$. For equal masses
$64F_\mu(b+x)=V\sum_i|\lambda_i(x)|$. Since $\sum_i\lambda_i(x)=1$,
the minimizers are exactly the points of $K$ after translating back.
Conversely $\min F_\mu=V/64$ forces $F_\mu(b)=V/64$ by
\eqref{eq:main}. This proves Theorem~\ref{th:main}.
Theorem~\ref{th:sample} follows by taking the empirical law and
its own convex hull. If that hull has volume zero, every summand
at the mean is zero.

\term{Separating the conditions}
For any tetrahedron $H$ with zero in its interior, put mass $1/4$
at zero. With the remaining probability choose $a_i$ with
probabilities $q_i$ and multiply it independently by $1$ or
$1/2$ with equal probabilities. Then $b=0$, $s=9/16$ and polar
equality holds. Taking the multiplier constantly $1/2$ makes the
support hull strictly smaller than $H$ and still gives polar equality.
For a vertex law on all four vertices with $q_j>0$ for each $j$
and $q_i$ uniquely largest,
\eqref{eq:tetra} gives the unique minimizer $a_i$, since the
coefficient of $|\lambda_i|$ is strictly smallest. This illustrates
why a bound at the mean does not identify a median in general.

\term{Distinct sites}
For $n=4k$, fix a tetrahedron of volume $V>0$. Take $k$ distinct
sites inside or on it near each vertex, including the vertex itself. As the clusters shrink, the costs converge
uniformly on compact sets. The homogeneous parts used in the
coercivity argument converge uniformly on the sphere and their
limiting minimum is positive. Thus a fixed ball contains all
minimizers once the clusters are sufficiently small. Both the
values at the means and the minima tend to $n^3V/64$ in the
volume-sum normalization. For $k>1$ this is the supremum over
distinct sites with hull volume $V$, unattained by Theorem~\ref{th:sample}.

\section{The finite comparison in simplex coordinates}\label{sec:finite}
We give the three-dimensional dictionary for the section and
projection in \cite[Proposition~4.1, pp.~13--14]{FHLX}. It explains
why the finite forward comparison is already present there, and
how to pass in the reverse direction.

Let $\Delta_{m-1}$ be the probability simplex in $\R^m$ and
$C_m=[-1/2,1/2]^m$. Let $E$ run over three-dimensional subspaces
of $\mathbf1^\perp$ and $w$ over positive probability vectors, for
all $m\ge4$. Put $S=(w+E)\cap\Delta_{m-1}$. Volumes in these
subspaces are intrinsic.

\begin{proposition}\label{pr:constants}
With full affine span in the middle supremum,
\begin{equation}\label{eq:constants}
 \sup_P\frac{|\Pi P|}{|P|^2}
 =162\sup_{K,\mu}\frac{F_\mu(b)|Q|}{s^3}
 =27\sup_{m,E,w}|S|\,|\pr_E C_m|=18 .
\end{equation}
In the first supremum polytopes suffice. In the second, laws
supported on the vertices of their own hulls suffice.
\end{proposition}

\begin{proof}
Start with a finite list of centered atoms $v_i=p_i-b$ and positive
weights $w_i$. Let $H_0=\conv\{v_i\}$ and $Q_0=H_0^\circ$.
Define
\[
 (Ax)_i=-w_i\vct{v_i}{x},\qquad E=\operatorname{im}A,\qquad
 J_A=\sqrt{\det(A^\top A)} .
\]
Full span gives rank three and balance gives $E\subset\mathbf1^\perp$.
Since the $i$th coordinate of $w+Ax$ is $w_i(1-\vct{v_i}{x})$,
\[
 S=w+AQ_0,\qquad |S|=J_A |Q_0| .
\]
The map $A^\top$ annihilates $E^\perp$ and has Jacobian $J_A$
on $E$, by the singular values. Its image of $C_m$ is the centered
segment sum with generators $w_i v_i$ up to sign. Hence
\begin{equation}\label{eq:jac}
 J_A|\pr_E C_m|=6F_\mu(b),\qquad
 |S|\,|\pr_E C_m|=6F_\mu(b)|Q_0|.
\end{equation}
Conversely $v_i=-\pr_E e_i/w_i$ in $E$, with probabilities $w_i$,
gives a centered law for which $A$ is the inclusion of $E$.

For a prescribed $H\supseteq H_0$ we only know $Q\subseteq Q_0$,
so $w+AQ$ may be a proper subset of $S$.
Apply \eqref{eq:jac} to the radial law $\nu$ instead. Its support
spans, its hull lies in $H$, and its hull's polar therefore
contains $Q$. Using \eqref{eq:rescale} shows that the middle
supremum in \eqref{eq:constants}, including its factor, is at most
the last. The same holds for arbitrary laws by the cell approximation
in Section~\ref{sec:direct}. It keeps $b$ and $Q$ fixed and
preserves full span for small mesh, since four affinely independent
support points have neighborhoods of positive mass on which affine
independence persists. The bounded gauge expectations converge.

To see the construction of Feng et al.\ explicitly, write
$\xi_i=\pr_E e_i$. Their polytope $U$ in $E$ has facet area vectors
$-\xi_i$ after zero vectors are dropped and positive parallel
vectors are combined \cite[(4.3)--(4.7)]{FHLX}. Cauchy's formula gives
$\Pi U=\pr_E C_m$. Moreover
\[
 h_{S-w}(-\xi_i)=w_i h_{Q_0}(v_i)\le w_i,\qquad
 3\vol(U,U,S-w)=\sum_i w_i h_{Q_0}(v_i)\le1.
\]
Minkowski's first inequality then gives
$27|S|\,|\pr_E C_m|\le|\Pi U|/|U|^2$. This is their forward
inequality. In fact, viewing $A$ as an isomorphism onto $E$, set
$G=\sqrt{J_A}\,A^{-1}$. Area vectors transform under $G$ by
$|\det G|G^{-\top}=A^\top|_E$. Thus $GU$ has area vectors
$-A^\top\xi_i=w_i v_i$, with the same conventions on rows.
It is precisely the body $L$ of Section~\ref{sec:direct} up to
translation.

Finally, translate a polytope $P$ to contain zero in its interior.
For its facet data $(A_i,u_i,h_i)$ take
\[
 K=P^\circ,\qquad v_i=u_i/h_i,\qquad w_i=A_i h_i/(3|P|).
\]
Facet balance and the pyramid formula give a probability law of
mean zero on the vertices, with $Q=P$ and $s=1$. Its segment sum
is $\Pi P/(3|P|)$. Hence $162F_\mu(0)|Q|=|\Pi P|/|P|^2$.
Density of polytopes and continuity of projection volumes close
the cycle. The value follows from \eqref{eq:proj}.
\end{proof}

\section{A deficit identity in each direction}\label{sec:dir}
Let $P$ be any three-dimensional convex body, $g$ its volume
centroid, and $u$ a unit vector. Measure depth $t$ from the upper
supporting plane, so $0\le t\le w=h_P(u)+h_P(-u)$.
Project the section at depth $t$ orthogonally to $u^\perp$ and call
the result $B_t$. Define
\[
 A(t)=|B_t|_2,\quad B=\int_0^w B_t\dd t,\quad
 M=\int_0^w tA(t)\dd t=|P|h_{P-g}(u).
\]
Here $h_B=\int_0^w h_{B_t}\dd t$. Up to the identification of
the base interval, $B$ is the fiber body for projection onto the
line spanned by $u$ in the convention of
\cite[Definition~2.3 and Proposition~2.7, (2.3)]{MM}. Write $m(t,s)$
for the mixed area of $B_t,B_s$, normalized so that the cross term
in $|aB_t+bB_s|_2$ is $2ab\,m(t,s)$. Set $\Pi^2 P=\Pi(\Pi P)$.

\begin{theorem}\label{th:dir}
For every $P,u$ as above,
\begin{align}
 18M-h_{\Pi^2 P}(u)
 &=3w^2 A(w)+6|B|_2-|B-B|_2 \notag\\
 &\quad+6\int_0^w\!\int_0^t
 [2A(t)+(s-t)A'(t)-2m(t,s)]\dd s\dd t .\label{eq:deficit}
\end{align}
Each of the three terms (boundary, difference body, integral)
is nonnegative. In particular
\begin{equation}\label{eq:dir}
 h_{\Pi^2P}(u)+3w^2A(w)\le18|P|h_{P-g}(u).
\end{equation}
Equality in \eqref{eq:dir} holds precisely for the convex hull of
two sections on the supporting planes which project to positively
homothetic triangles, allowing one of the two to be a point.
With the boundary term omitted, equality holds precisely for a
triangular pyramid with its base at depth zero and apex at depth $w$.
Both constants are sharp.
\end{theorem}

\begin{proof}
The sections are Hausdorff continuous, including at the ends.
Compactness gives upper semicontinuity, and interpolating each point
of a given section with any point at a fixed depth on the appropriate
side gives the reverse inclusion in the limit. Every interior section has positive area. The function
$\sqrt{A}$ is concave by Brunn--Minkowski and continuous on the
closed interval. For absolute continuity integrate
its monotone derivative on interior intervals and pass to the ends
on each side of a maximum. Thus $A$ is absolutely continuous too.

For each unit $v\perp u$, the area of the projection of $P$ along $v$ is the
integral of the full widths of $B_t$ along $u\times v$. It follows
that $\pr_{u^\perp}\Pi P$ is a quarter turn of $B-B$, whence
\[
 h_{\Pi^2 P}(u)=|B-B|_2\le 6|B|_2
\]
by the planar Rogers--Shephard inequality \cite{RS}. For a
short proof of this planar step and its equality case, see
Lemma~\ref{lem:planar} below. On the other hand
$(1-\lambda)B_t+\lambda B_s\subset B_{t+\lambda(s-t)}$ for
$0\le\lambda\le1$. At each differentiability point of $A$ take
right derivatives of area at $\lambda=0$. This gives
\[
 2m(t,s)\le2A(t)+(s-t)A'(t)
\]
for all $s$. Bilinearity and continuity of mixed area give
$|B|_2=2\int_0^w\int_0^t m(t,s)\dd s\dd t$. The integrated right
side is
\[
 \int_0^w(2tA(t)-t^2 A'(t)/2)\dd t=3M-w^2 A(w)/2 .
\]
Subtracting the two integrals proves \eqref{eq:deficit}.

Equality after retaining the boundary term forces $B$ to be a triangle
by planar Rogers--Shephard equality. On each vertex normal cone of
$B$, its support function is additive. For a fixed pair of arguments
in that cone the subadditivity gap of $h_{B_t}$ is nonnegative and
continuous in $t$ with integral zero. It vanishes for every $t$.
Thus every $h_{B_t}$ is linear on each of the three cones.
Each section is a point or a positive homothet of $B$ since its edge
normals can only be the three side normals and no two are opposite.
Write $B_t=z(t)+a(t)B$. On the open interval $a>0$ and it is locally
absolutely continuous since $a(t)=\sqrt{A(t)/|B|_2}$. Integral equality gives
$a(s)=a(t)+(s-t)a'(t)$ for almost every $s<t$. For almost every $t$
this holds on $[0,t]$ by continuity in $s$. Take such $t$ tending
to $w$. The affine expressions agree on overlapping intervals, so
$a$ is affine up to the ends by continuity. Interpolating the two end sections
now fills every interior section, by containment and equal area.
The converse follows by direct substitution. Omitting the boundary
term requires also $A(w)=0$, which in this family means a point
at depth $w$. A triangular pyramid
with apex at the bottom attains the factor $18$. A triangular prism
attains equality with positive $A(w)$.
\end{proof}

\term{What the three terms measure}
Take $w=1$. Three elementary families separate the terms in
\eqref{eq:deficit}.
\begin{itemize}
\item For a triangular prism with $B_t=C$ the whole deficit is
the boundary term $3|C|_2$.
\item Let the two end sections be perpendicular unit segments
and take their convex hull in space. The projected intermediate
sections are rectangles with side lengths $t$ and $1-t$. Here
$M=1/12$ and $B$ is a square of side $1/2$. Only the difference
body term survives, with value $1/2$. This $P$ is a tetrahedron,
but the chosen direction has $\eta_P(u)=1/3$.
\item Let $C$ be a triangle containing the origin and let $f_a$ be
the continuous piecewise linear function on $[0,1]$ with values
$0,1,0$ at $0,a,1$, for $0<a<1$. Take $B_t=2f_a(t)C$.
Concavity gives a convex body, $B=C$, and
$M=(1+2a)|C|_2/3$. Only the integral term survives, with value
$12a|C|_2$.
\end{itemize}
The end sections are genuine exposed faces. In a polytope
approximation at fixed $u$ the lower face can collapse even if
the bodies converge. Including a point of the upper face and
increasingly fine nets of the lower face in the approximating
hulls preserves both levels and makes the lower areas converge.
The direct argument above needs no such approximation.

\begin{corollary}\label{cor:scalar}
For every three-dimensional convex body $P$, $|\Pi P|\le18|P|^2$
with equality exactly for tetrahedra.
\end{corollary}
\begin{proof}
For facet vectors $a_i=A_i u_i$ of a polytope,
$\Pi P=\sum_i[-a_i/2,a_i/2]$. Planar extrusion gives
$h_{\Pi^2P}(u)=\sum_{j<k}|\det(u,a_j,a_k)|$. Thus
\begin{equation}\label{eq:sum}
 \int h_{\Pi^2P}\dd S_P=3|\Pi P|,\qquad
 \int h_{P-g}\dd S_P=3|P| .
\end{equation}
The first counts each triple three times and is the integral form
of \cite[(2.7)]{CFLXX}. See also \cite[(5)]{Sar}. The second sums pyramids.
Both identities pass to arbitrary bodies by weak continuity of
surface area measures and uniform convergence of support functions.
Integrate \eqref{eq:dir}, dropping its boundary term. Equality forces
$h_{\Pi^2P}(u)=18M$ for $S_P$-almost every $u$. Any one such direction
forces $A(w)=0$ and the triangular hull description forces a
tetrahedron. Conversely every facet direction of a tetrahedron
has this property.
\end{proof}

\term{Comparison of methods}
In \cite[Section~5, (5.3)--(5.9)]{CFLXX}
the expansion $|\Pi P|=b'/3+c'$ uses Schneider's mixed translative
functional. The inclusions in dimensions six and nine give
$c'\le9|P|^2$ and $b'\le27|P|^2$, respectively.
Feng et al.\ \cite[Propositions~3.3--3.4, (3.19), (3.23)]{FHLX}
reduce equality to a generalized pyramid and compute its ratio as
$\frac94(2+|B_0-B_0|_2/|B_0|_2)$ for base $B_0$.
Their rigidity proof and ours use the planar equality case.
The present calculation keeps one oriented support distance, the
opposite face, and the mixed-area gap before integration.
Saroglou \cite[p.~4, Theorem~1.2]{Sar} studied extremal directional
ratios and gave the sharp upper bound $8$ for centered
three-dimensional zonoids. In his notation
$\min_u\eta_P(u)=1-M(P-g)/18$. His $M(\cdot)$ is the maximum
of the directional ratio before division by $18$, whereas our
$M$ is the first moment of the sections.

\subsection{Planar contacts and the difference body}\label{sec:contacts}
We record the planar argument needed for stability. It also supplies
the Rogers--Shephard step used in Theorem~\ref{th:dir} without
any use of projection inequalities. For a planar body $B$ define
its Minkowski asymmetry by
\[
 a(B)=\min\{a\ge1:-(B-z_0)\subseteq a(B-z_0)
                         \text{ for some }z_0\in\R^2\}.
\]
Contact points for this problem occur in
B\"or\"oczky \cite[Section~5, Lemma~12]{Bor}. For the relation
with circumscribed simplices and their common supporting
hyperplanes see \cite[Theorem~2 and Lemma~13]{BY} and
\cite[Proposition~2.1 and Remark~2.2]{BGG}. We give details because
we will use the same triangle at every depth.

\begin{lemma}\label{lem:planar}
For each planar convex body $B$,
\begin{equation}\label{eq:asym}
 |B-B|_2\le(2+2a(B))|B|_2\le6|B|_2.
\end{equation}
The area ratio is six precisely for triangles. If $a(B)>1$,
there is a triangle $C\supset B$ with affine coordinates $x_i$ such
that $\min_B x_i=0$ for $1\le i\le3$, and
\begin{equation}\label{eq:Delta}
 \delta_i=1-\max_Bx_i\ge0,\qquad
 \Delta=\sum_i\delta_i=2-a(B).
\end{equation}
With $A_C=|C|_2$ one then has
\begin{equation}\label{eq:hex}
 |B-B|_2/A_C\le6-4\Delta+2\Delta^2/3 .
\end{equation}
\end{lemma}

\begin{proof}
Write $w(n)=h_B(n)+h_B(-n)$ and maximize $\tau\ge0$ over
$z_0,\tau$ subject to
\[
 \vct{z_0}{n}+\tau w(n)\le h_B(n)\qquad(\|n\|=1).
\]
Interior points make positive $\tau$ feasible. The center belongs
to $B$, and opposite constraints yield $\tau\le1/2$, so a maximum
is attained. For $d(n)=h_B(n)-\vct{z_0}{n}$ the inequalities
are equivalent, when $\tau>0$, to
$w(n)-d(n)\le(1/\tau-1)d(n)$. Thus $a(B)=1/\tau-1$ at the
optimum. Monotonicity of mixed area gives
$\vol_2(B,-B)\le a(B)|B|_2$, where $\vol_2$ has the same
normalization as $m(t,s)$. Expansion proves the first inequality
in \eqref{eq:asym}.

The active normals have zero in their convex hull. Otherwise a
translation direction decreases their scalar products uniformly,
and does so on an open neighborhood of the active set. On the
compact complement the constraints have uniform slack. A small
translation would therefore allow a larger $\tau$. By planar
Carath\'eodory a minimal balancing set has at most three members.
When $a(B)>1$ it cannot be an opposite pair, which would force
$\tau=1/2$. Thus three active supports bound a triangle $C$.
Its $i$th affine coordinate is proportional to the corresponding
support slack. Hence
\[
 \min_B x_i=0,\qquad x_i(z_0)=\tau\max_B x_i,\qquad
 \sum_i\max_Bx_i=1/\tau .
\]
This gives \eqref{eq:Delta} and $a(B)\le2$. If the area ratio is
six, then $\Delta=0$ and $B$ contains all three vertices of $C$.
Conversely a triangle has difference body of area six times its own.
The case $a(B)=1$ already gives an area ratio at most four.

For \eqref{eq:hex} write $u_i$ for the differences of affine
coordinates. The difference body is contained in
$\sum_i u_i=0$, $|u_i|\le1-\delta_i$. Begin with the hexagon
$|u_i|\le1$ representing $C-C$. In the $(u_1,u_2)$ plane,
$A_C$ is represented by area $1/2$. For $u_1=1-s$,
$0\le s\le\delta_1$, the interval for $u_2$ is $[-1,s]$.
Thus the two strips for index $i$ remove $4\delta_i+2\delta_i^2$
units of $A_C$. Since $\Delta<1$, strips of like sign cannot
overlap. Opposite strips for distinct indices overlap in rectangles,
two for each unordered pair. There are no triple overlaps. Adding
the rectangles back gives
\[
 6-4\Delta-2\sum_i\delta_i^2+4\sum_{i<j}\delta_i\delta_j
 =6-4\Delta+2\Delta^2-4\sum_i\delta_i^2
 \le6-4\Delta+\tfrac23\Delta^2 .
\]
\end{proof}

In the notation $\lambda_C(B)$ for the least scale of a translate
of a positive dilate of $C$ containing $B$, the three contacts give
$\lambda_C(B)=1$. The opposite inequalities give
$\lambda_{-C}(B)=\sum_i\max_B x_i-1=a(B)$.
This identifies the planar ratio in \cite{BY}. The next step is
to distribute the three coordinate gaps over the sections of $P$.

\section{Stability from one direction}\label{sec:stability}
Recall $\eta_P$ and $\omega(P)$ from \eqref{eq:defratios}, and set
\[
 \rho(P)=\max\{|T|/|P|: T\subseteq P\text{ a tetrahedron}\}.
\]
This maximum exists by compactness of $P^4$.

\begin{theorem}\label{th:stable}
For every three-dimensional convex body $P$,
\begin{equation}\label{eq:stable}
 1-\rho(P)\le \tfrac92\sqrt{\min_{\|u\|=1}\eta_P(u)}
              \le \tfrac92\sqrt{\omega(P)} .
\end{equation}
The exponent $1/2$ cannot be increased in either estimate, even
allowing a different constant. The optimal coefficient is not
determined here.
\end{theorem}

The strategy is to choose three points in each section by the same
three supporting directions. Joining them to a fixed point on the
opposite face gives candidate tetrahedra. The loss in their base
areas also appears in a first moment estimate. Combining the estimates
before bounding this loss keeps its coefficient small.

\subsection{One triangle for all depths}
By \eqref{eq:sum}, $\eta_P$ has mean $\omega(P)$ under the
probability measure $h_{P-g}\dd S_P/(3|P|)$. It is continuous and
nonnegative. Fix any unit $u$ and abbreviate $\eta=\eta_P(u)$,
$\rho=\rho(P)$. For $\eta=0$ Theorem~\ref{th:dir} forces a
tetrahedron, and for $\eta\ge4/81$ the bound $1-\rho\le
\tfrac92\sqrt\eta$ is automatic. In the remaining case write
$h=\sqrt\eta\in(0,2/9)$. Dilate $P$ so that its width $w$ in
direction $u$ is one, which leaves $\rho,\eta$ unchanged.

In the sectional notation of Section~\ref{sec:dir} we have
\begin{equation}\label{eq:chain}
 18(1-\eta)M=|B-B|_2\le6|B|_2\le18M .
\end{equation}
Combining with \eqref{eq:asym} gives $a(B)\ge2-3\eta>1$.
Use Lemma~\ref{lem:planar} to fix $C,x_i,A_C$ from now on, so
$0\le\Delta\le3h^2$. In this section $r$ will denote a sectional
scale. Put
\[
 \ell_i(t)=\min_{B_t}x_i,\qquad r(t)=1-\sum_i\ell_i(t).
\]
The three inequalities $x_i\ge\ell_i(t)$ enclose $B_t$ in a
translate of $r(t)C$, with scale zero for a point. This is the smallest
scale of $C$ that suffices. The $\ell_i$ are continuous and
convex by continuity and interpolation of sections.
The depth interval has length one, so the maximum and minimum
of each affine coordinate on $B$ equal the integrals of the
corresponding extrema on $B_t$. Thus $r$ is nonnegative,
continuous and concave, $\int_0^1r=1$, and
\begin{equation}\label{eq:sectionerrors}
 d_i(t)=\ell_i(t)+r(t)-\max_{B_t}x_i\ge0,\quad
 D(t)=\sum_i d_i(t),\quad \int_0^1D=\Delta .
\end{equation}

Choose a point of $B_t$ maximizing each coordinate, and write
$A_{\triangle}(t)$ for the area of their triangle. Then
\begin{equation}\label{eq:area}
 r^2-rD\le A_{\triangle}(t)/A_C\le A(t)/A_C\le r^2 .
\end{equation}
For $r>0$ take the three columns of barycentric coordinates in
the enclosing triangle. Their matrix $W_0$ is nonnegative with
column sums one and diagonal $1-d_i/r$. Each column of $I_3-W_0$ sums to zero. This matrix is column
diagonally dominant with nonnegative diagonal. Its determinant vanishes and
its principal minors of order two are nonnegative. Expanding
$\det(I_3-(I_3-W_0))$ gives $\det W_0\ge1-D/r$.
The area ratio to the enclosing triangle is $|\det W_0|$.
When $r=0$ all areas vanish. No measurable selection of the three
points is needed, since only the explicit lower bound is integrated.

\subsection{Two moments and the variance of the peak}
Unless limits are specified, the integrals in the remainder of
this proof are over $[0,1]$ in the variable $t$. For $0<a<1$ put
$f_a(t)=\min(t/a,(1-t)/(1-a))$ and set $f_0=1-t$, $f_1=t$.
There is a random peak $a$ in $[0,1]$ such that
\begin{equation}\label{eq:mixture}
 r(t)=2\E f_a(t).
\end{equation}
For a piecewise affine $r$, first subtract the linear interpolant
of its endpoint values. Match each interior downward slope jump
of size $c$ at $a$ by $c\,a(1-a) f_a$. The remainder has no slope
jump and vanishes at both endpoints. All coefficients, including
the two endpoint values, are nonnegative and sum to two because
$\int f_a=1/2$. For a continuous concave $r$ interpolate on finer
meshes and normalize each interpolant to integral one. They converge
uniformly. Take a weakly convergent subsequence of the corresponding
peak distributions on $[0,1]$. For fixed $0<t<1$, $a\mapsto f_a(t)$
is continuous even at $a=0,1$. This proves \eqref{eq:mixture} in
the interior and then at the ends by bounded convergence in $t$.

Define
\[
 p=\E a,\qquad q=\E[a(1-a)],\qquad G(t)=r(t)-2(1-t).
\]
Integration on either side of the peak gives
\[
 \int tf_a=\frac{1+a}{6},\qquad
 \int t(1-t)f_a=\frac{1+a(1-a)}{12},\qquad \int f_a^2=\frac13 .
\]
Thus $\int tG=p/3$ and $\int t(1-t)G=q/6$. Expanding the square,
\[
 E_*:=3\int tr^2-1=2q+3\int tG^2 .
\]
The Gram matrix of $1,1-t$ in $L^2(t\dd t)$ is
$\left(\begin{smallmatrix}1/2&1/6\\1/6&1/12\end{smallmatrix}\right)$,
with inverse $\left(\begin{smallmatrix}6&-12\\-12&36\end{smallmatrix}\right)$.
Orthogonal projection therefore gives
$3\int tG^2\ge2p^2-4pq+3q^2$. In particular
\begin{equation}\label{eq:gram}
 \Phi:=q+(p-q)^2+\tfrac12q^2\le E_*/2 .
\end{equation}

We also keep track of the variance of $a$. Let
$\Psi=1-p+p^2+q=1-\operatorname{Var}(a)\ge3/4$.
Since $\int(t-1/2)(2f_a-r)=(a-p)/3$ and
$\int(t-1/2)^2=1/12$, Cauchy--Schwarz gives
\[
 4/3-\int r^2=\E\int(2f_a-r)^2\ge4\operatorname{Var}(a)/3.
\]
Consequently
\begin{equation}\label{eq:variance}
 |P|\le A_C\int r^2\le\tfrac43 A_C\Psi .
\end{equation}

\subsection{Combining the section errors}
Put $y=r/2$. By \eqref{eq:area},
$\int tr^2\le M/A_C+\int trD$. Substituting \eqref{eq:chain}
and the strip estimate \eqref{eq:hex} into \eqref{eq:gram} yields
\begin{equation}\label{eq:key}
 \Phi\le
 \frac{h^2-2\Delta/3+\Delta^2/9}{2(1-h^2)}+3\int tyD .
\end{equation}
On the other hand the triangle selected at depth $t<1$ and a
point at depth one span a tetrahedron of volume
$(1-t)A_{\triangle}(t)/3$. Using \eqref{eq:area} and \eqref{eq:variance}
gives
\begin{equation}\label{eq:join}
 y^2-yD/2\le\frac{\rho\Psi}{1-t}.
\end{equation}

We average \eqref{eq:join} near the upper face, over an interval
of length proportional to $h$. Put
\[
 z=9h/8<1/4,\quad W(t)=(1-2t)\ind_{[0,z]}(t),\quad
 I=\int W=z(1-z).
\]
Then
\begin{equation}\label{eq:weights}
 N=\int tW=\tfrac12z^2-\tfrac23z^3,\qquad
 \theta=N/I,\qquad \int\frac{W}{1-t}\le J:=z-z^2/2 ,
\end{equation}
where the bound uses $(1-2t)/(1-t)\le1-t$.
The coefficient needed to combine the errors is bounded by
\begin{equation}\label{eq:coefficient}
 (W+6t)y\le\tfrac32(1+p)^2.
\end{equation}
Indeed $f_a(t)\le1-t+a$ by splitting at $t=a$, so
$ty\le t(1-t+p)\le(1+p)^2/4$. On $[0,z]$ we instead use
$(1+4t)(1-t+p)\le3/2+2p$, by monotonicity up to $1/4$.

Multiply \eqref{eq:join} by $W$, integrate and add \eqref{eq:key}.
The integral of the combined error is $\frac12\int (W+6t)yD$.
By \eqref{eq:sectionerrors} and \eqref{eq:coefficient},
\begin{align}
 \Phi+\int Wy^2-\rho\Psi J
 &\le \frac{h^2-2\Delta/3+\Delta^2/9}{2(1-h^2)}
                +\tfrac34(1+p)^2\Delta \notag\\
 &\le U:= z^2\big[\tfrac{16}{9}(1+p)^2-\tfrac{32}{81}\big].
 \label{eq:combined}
\end{align}
The derivative of the first right-hand side with respect to $\Delta$
is at least $3/4-1/(3(1-h^2))>0$. At $\Delta=3h^2$ the first right-hand side
equals $h^2[9(1+p)^2/4-1/2]$. We also have
\begin{equation}\label{eq:segment}
 \Phi\le U
\end{equation}
by applying the same error bound to \eqref{eq:key} alone.

\term{A lower bound for the average}
For $t\le z$ and $a>0$,
\[
 1-t-f_a(t)\le a(1-2t)+(1-a)(1-2t-t/a)_+ ,
 \qquad x_+=\max(x,0).
\]
For $t\le a$ the two sides agree before taking the positive part.
For $t\ge a$ the left side is nonpositive. At $a=0$ use zero on
the right. The positive part has $W$-weighted integral at most
$a/2$ since $W\le1$ and $(1-2t-t/a)_+\le(1-t/a)_+$.
Average first over the peaks and then over the interval. Jensen's
inequality and \eqref{eq:combined} now give
\begin{equation}\label{eq:loss}
 \frac{\int Wy}{I}\ge R:=1-\theta-(1-2\theta)p-\frac{q}{2I},
 \qquad IR_+^2+\Phi\le U+\rho\Psi J .
\end{equation}

\subsection{A scalar comparison and the sign of the lower bound}
The geometry of the proof is contained in \eqref{eq:segment}
and \eqref{eq:loss}. The following calculation is independent of
the body. It uses the exact weighted mean $\theta$, even though
$\theta\le z/2$ would suffice for some of the estimates.

\begin{lemma}\label{lem:scalar}
For $0<z<1/4$ and all real $p,q$, with the definitions above,
\begin{equation}\label{eq:scalar}
 Q_z(p,q):=IR^2+\Phi-U-(1-4z)J\Psi>0 .
\end{equation}
\end{lemma}
\begin{proof}
Put $k=(1-4z)J$, $\alpha=16z^2/9$, $X=(p,q,1)^\top$ and
\[
 C_0=\begin{pmatrix}
 1-\alpha-k & -1 & k/2-\alpha\\
 -1 & 3/2 & (1-k)/2\\
 k/2-\alpha & (1-k)/2 & -112z^2/81-k
 \end{pmatrix},
 \qquad b_0=\begin{pmatrix}2N-I\\-1/2\\I-N\end{pmatrix}.
\]
Then $X^\top C_0X=\Phi-U-k\Psi$ and $b_0^\top X=IR$, so
$Q_z=X^\top M_zX$ for $M_z=C_0+b_0b_0^\top/I$.
The first diagonal entry is at least $1-\alpha-k>1/2$.
The other two entries of the symmetric leading block are
$-1/2-\theta$ and $3/2+1/(4I)$. Since
$0\le\theta\le z/2\le1/8$, its determinant exceeds
$3/4-(5/8)^2>0$.

For the last minor, multilinearity eliminates all terms with
two columns proportional to $b_0$. Hence
\begin{equation}\label{eq:cert}
 I\det M_z=I\det C_0+b_0^\top\operatorname{adj}(C_0)b_0
          =\frac{z^2}{46656}\,P_*(z).
\end{equation}
The middle expression has degree at most twelve. For ease of
checking, expansion gives
\begin{align*}
 P_*(z)={}&10116+16236z-171965z^2-346614z^3\\
           &+670170z^4-418590z^5-429558z^6\\
           &+1364040z^7-1293408z^8+528768z^9-82944z^{10}.
\end{align*}
Here $P_*(0)=10116$ and $P_*(1/4)=181$. To check concavity,
differentiate twice and work downwards from degree eight.
Whenever the current coefficient $c$ of $z^j$ is positive and
$j\ge1$, bound that term by $(c/4)z^{j-1}$. This gives
\[
 P_*''(z)\le-343930-69174z-8012880z^3
                 -62913024z^6-7464960z^8<0.
\]
Thus $P_*$ is positive on the whole interval. All leading
principal minors are positive and $X\ne0$, as required.

One can also check the sign directly without differentiating.
For $v=1/z-4\ge0$, the coefficients of
$(v+4)^{10}P_*(1/(v+4))$ in ascending powers of $v$ are
\[
\begin{gathered}
189792256,\ 7144374272,\ 14513163712,\ 13293600296,\\
7090223506,\ 2417002610,\ 545045554,\ 81193322,\\
7696051,\ 420876,\ 10116 .
\end{gathered}
\]
All are positive, and the value at $z=0$ was given above.
\end{proof}

\begin{proof}[Completion of the estimate in Theorem~\ref{th:stable}]
We must still justify replacing $R_+$ by $R$ in \eqref{eq:loss}.
The set $\Phi\le U$ in the $(p,q)$ plane is convex, since
the quadratic part of $\Phi-U$ has first diagonal entry
$1-16z^2/9>8/9$ and determinant $\tfrac32(1-16z^2/9)-1>0$.
It contains the origin and, by \eqref{eq:segment}, the actual
$(p,q)$. Along the joining segment $q\ge0$ and
$\Psi=1-p+p^2+q\ge3/4$. A zero of $R$ would give $Q_z\le0$,
contradicting Lemma~\ref{lem:scalar}. Since $R(0,0)=1-\theta>0$,
the actual $R$ is positive. It follows from \eqref{eq:loss} that
\[
 (1-4z)J\Psi<IR^2+\Phi-U\le\rho J\Psi .
\]
Hence $\rho>1-4z=1-\tfrac92 h$ in the case under consideration.
Taking the minimum deficit over directions and using its weighted
mean gives \eqref{eq:stable}.
\end{proof}

\subsection{Truncations and the optimal exponent}\label{sec:cuts}
Two related truncations clarify the origin of the obstruction.
The stability problem for Zhang's inequality involves
\[
 Z(P)=|P|^2|(\Pi P)^\circ|,\qquad
 \text{whereas here}\qquad \mathcal P(P)=|\Pi P|/|P|^2 .
\]
Their product is the volume product of $\Pi P$, which varies with
$P$. For example it is $16\pi^2/9$ for a ball and $32/3$ for a
cube, since their projection bodies are again a ball and a cube.
The two deficits therefore require separate calculations.

\term{All four vertices}
B\"or\"oczky \cite[Theorem~3 and Example~19]{Bor} used a simplex
with all its vertices truncated in studying $Z$. The construction
already provides the order obstruction for \eqref{eq:stable}.
Indeed let $T$ be a tetrahedron and retain
$P^{\rm all}_t=\{x\in T:\lambda_i(x)\le1-t\text{ for all }i\}$,
where $0<t<1/2$ and the $\lambda_i$ are its affine coordinates.
Each old facet loses three area fractions $t^2$, while the new
opposite facet restores one such fraction in Cauchy's formula.
The four removed corners have disjoint interiors. Thus
\[
 \Pi P^{\rm all}_t=(1-2t^2)\Pi T,\qquad
 |P^{\rm all}_t|=(1-4t^3)|T|,\qquad
 1-\omega(P^{\rm all}_t)=\frac{(1-2t^2)^3}{(1-4t^3)^2}.
\]
The volume of an inscribed tetrahedron relative to $|T|$ is the
absolute determinant of its four barycentric columns. Each column
has squared norm at most $(1-t)^2+t^2$ by convexity, since the
vertices of the capped probability simplex are permutations of
$(1-t,t,0,0)$. Indeed at most one coordinate can be strictly
between its bounds at a vertex. Hadamard's inequality gives
\[
 \rho(P^{\rm all}_t)\le
 \frac{((1-t)^2+t^2)^2}{1-4t^3}=1-4t+O(t^2),
 \qquad \omega(P^{\rm all}_t)=6t^2+O(t^3).
\]
In particular, a uniform coefficient multiplying $\sqrt{\omega}$
must be at least $4/\sqrt{6}$. This inference uses the truncation
construction and the preceding direct computations.

\term{One vertex}
The one-corner family also appears, after a permutation of
barycentric coordinates, in \cite[Section~5, Proposition~5.1]{Hex}
for Zhang and mixed-volume B\'ezout inequalities. We cite that
public manuscript solely to identify the family. We compute $\rho$ and $\omega$ directly.

Take $T=\conv(0,e_1,e_2,e_3)$ and
$P_t=T\cap\{x_3\le1-t\}$, $0<t<1$. Then
$|P_t|=(1-t^3)/6$. There exists a maximum-volume inscribed
tetrahedron all of whose vertices are vertices of $P_t$. Indeed,
successive maximization of a separately convex function allows
each point to be replaced by a vertex without decreasing the
maximum. This is an existence statement. The full lower triangle
joined to any relative interior point of the upper triangle will
also attain the maximum.

To see this, take four of the six vertices. With three on the
lower level the absolute edge determinant is $1-t$, and with
three on the upper level it is $t^2(1-t)$. With two on each
level it is the height times the absolute planar determinant of
the two edges. The edge lists differ by a factor $t$ and the
unscaled planar determinant is zero or one in absolute value.
The maximum is therefore $1-t$.

The three side area vectors are $-a e_1,-a e_2,a(1,1,1)$ with
$a=(1-t^2)/2$. Merging the collinear bottom and top generators
gives $b e_3$ up to sign, with $b=(1+t^2)/2$. Their absolute
minor sum is $a^3+3a^2 b$. Consequently
\begin{equation}\label{eq:onecut}
 \rho(P_t)=\frac{1-t}{1-t^3},\qquad
 1-\omega(P_t)=\frac{(1-t^2)^2(1+t^2/2)}{(1-t^3)^2}.
\end{equation}
As $t\downarrow0$, $1-\rho(P_t)\sim t$ and $\omega(P_t)\sim3t^2/2$.
This rules out every uniform exponent greater than $1/2$ for the
scalar bound, and hence for the directional bound since
$\min\eta_{P_t}\le\omega(P_t)$. This completes the proof of
Theorem~\ref{th:stable}.

\subsection{What a near-extremal Oja value controls}\label{sec:interface}
\begin{corollary}\label{cor:interface}
In the full-span case of Theorem~\ref{th:main}, let $S_L=\sigma$
as in Section~\ref{sec:direct}. With
$\delta=1-64F_\mu(b)/V$ one has
\[
 \omega(L)\le\delta,\qquad 1-\rho(L)\le\tfrac92\sqrt{\delta}.
\]
\end{corollary}
\begin{proof}
Equations~\eqref{eq:mink} and \eqref{eq:det} give the identity
\[
 \frac{64F_\mu(b)}{V}
 = s^3\,\frac{|\Pi L|}{18|L|^2}\,
   \frac{|L|^2|Q|}{\vol(L,L,Q)^3}\,
   \frac{64}{9V|Q|}.
\]
Each factor is at most one, the last by \eqref{eq:mahler}.
The product is therefore at most $1-\omega(L)$.
Apply Theorem~\ref{th:stable} to $L$.
\end{proof}

This controls the body reconstructed from surface area measure.
The estimate alone does not control $K$ or a distance between
probability laws. Nor does a small $\omega(L)$ force a small
$\delta$. For $0<\epsilon\le1$ put mass $1-\epsilon$ at the centroid of
a tetrahedron and split the rest equally among its vertices.
Then $L$ is a tetrahedron, but $64F_\mu(b)/V=\epsilon^3$.

For a different obstruction, take $K$ to be a tetrahedron
with centroid zero, choose a vertex uniformly, and independently
multiply it by a uniform radius in $[1-\epsilon,1]$, $0<\epsilon<1$.
The support hull is $K$ and $64F_\mu(0)/V=(1-\epsilon/2)^3$
by \eqref{eq:rescale}. Yet the law is nonatomic, so its total
variation distance $\sup_E|\mu(E)-\mu_0(E)|$ from any four-atom
law $\mu_0$ is one.

\term{Methods and computational checks}
OpenAI Codex assisted with proof development, counterexample searches
and the writing and execution of the checks. The revision sessions
recorded the model identifier \texttt{gpt-6.3-astra} (OpenAI,
December 2026). Local Python 3.12 scripts used rational arithmetic
to check the matrix polynomial, facet data, truncations and finite
examples. They made no model calls. This version contains the
mathematical arguments and certificates. The scripts are separate.

\section*{AI use declaration}
In addition to the research uses described above, OpenAI models
assisted with literature searches, source comparisons, drafting and
editing. No claim of independent human verification is made.

\end{document}